\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\ind}{\mathbf 1}

\hypersetup{
 pdftitle={Slow interchange and rapid regrafting on the same phylogenetic posterior},
 pdfauthor={Formal Phylogenetics},
 pdfsubject={Mixing times of Markov chains on evolutionary trees},
 pdfkeywords={phylogenetics, nearest-neighbor interchange, subtree pruning and regrafting, Markov chain mixing}
}
\title[Slow interchange and rapid regrafting]{Slow interchange and rapid regrafting\\
on the same phylogenetic posterior}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Štefankovič and Vigoda asked whether nearest-neighbor interchange
can mix slowly on a phylogenetic posterior where subtree pruning
and regrafting mixes rapidly. For each fixed $n\ge5$ we give a
mixture on $n$ taxa that chooses between two Jukes--Cantor trees
anew at each site. Fix sufficiently short branches.
With high probability as the alignment grows, every interchange
chain targeting the single-tree posterior has worst-case mixing
time at least exponential in alignment length, while the
regrafting heat bath mixes in $O(n^3)$ steps.

On five taxa a tree of small posterior mass beats every
interchange neighbor. One leaf move takes it to the mode.
A shared subtree preserves this obstruction on larger trees.

As extensions, we show that polynomially many sites suffice
for a suitable inverse-power branch scale and independent
exponential length priors of rate $4/3$. On the same event a
Metropolis chain proposing one regraft mixes in $O(n^4)$ steps.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Suppose that we want to sample a tree describing the ancestry of
species from an alignment of their DNA sequences. A common approach
is to run a Markov chain whose stationary distribution is the posterior
on trees. Starting at one possible tree, the chain repeatedly rearranges
branches. The time it takes to approach the posterior can depend on
which rearrangements are allowed.

A nearest-neighbor interchange (NNI) changes the pairing of the
four subtrees around one internal edge. Subtree pruning and regrafting
(SPR) detaches a subtree and reattaches it anywhere on what
remains. For example, one SPR can move a leaf from one end of a long
path to the other. A sequence of interchanges can accomplish this
move, but the intermediate trees may be unlikely.

Štefankovič and Vigoda \cite[\S4, p.~1210]{sv} asked whether chains
using NNI can mix slowly in a setting where an SPR chain provably
mixes rapidly. We answer that existence question. We use a mixture
to generate the data. The same paragraph asks whether their rapid
mixing theorem for data from a single tree extends to NNI.
That question remains open.

\subsection{The answer}
A low-probability tree can beat every interchange neighbor
while one regraft takes it to the most probable tree. We give
an example on unrooted binary trees with $n$ labelled leaves.
We fit a single Jukes--Cantor (JC) tree to the DNA alignment.
Use a uniform topology prior and any fixed branch length law
on each tree giving positive probability to every open box of
positive lengths. The SPR heat bath \cite[\S1.2]{sv} chooses a
cut at random and resamples the attachment in proportion to
the resulting trees' posterior weights.

Mixing time is the first time at which every starting tree gives
total variation distance at most $1/(2e)$ from the target.
We assign mixing time infinity if there is no such time.

\begin{mainanswer}\label{thm:main}
For every $n\ge5$ there are two topologies with a choice of
JC branch lengths in $[s,3s]$ for each sufficiently small $s>0$
such that the following holds. Fix such an $s$ and draw $N$
independent sites, choosing the tree afresh
with equal probabilities at each site. For all sufficiently large
$N$, with probability at least $1-e^{-cN}$, the following mixing
bounds hold for the same posterior.
\begin{itemize}
\item Every Markov chain on topologies with this stationary law
and only NNI moves and self-loops has mixing time at least $e^{c'N}$.
\item The SPR heat bath has mixing time at most $C n^3$.
\end{itemize}
Here $c,c'>0$ can depend on $n,s$ and $C$ is absolute.
On the same event the bounds hold for the normalized profile
likelihood, obtained by taking the supremum over positive branch lengths on
each tree.
\end{mainanswer}

The uniformity over NNI chains includes nonreversible rules for
choosing a neighbor. The lower bound comes from the time to leave a
particular tree, even if the chain always tries to move. Its stationary
probability is small, so the result concerns the worst starting tree.
We count transitions. Computing an integrated weight exactly can be
expensive.

\subsection{Extensions}
\emph{Growing trees.}
For a fixed taxon count, a statement about all sufficiently large
alignments gives little guidance about the data size required as the
tree grows. The next result puts the branch scale and sample size in
a common regime.

\begin{extension}\label{ext:joint}
There are absolute constants $c,C,K>0$ such that for $n\ge5$,
$0<s\le n^{-K}$ and $N\ge Cn^2/s$, the same pair of generating
trees obeys the following bounds with probability at least $1-\exp(-cNs/n)$.
\[
  \tau_{\rm NNI}\ge \exp\big(cNs\log(1/s)\big),\qquad
  \tau_{\rm SPR}\le Cn^3 .
\]
The targets are the posterior with independent exponential branch
lengths of rate $4/3$ and the normalized profile likelihood.
The NNI bound holds for every chain specified in the main theorem.
\end{extension}

In particular, $s=n^{-K}$ gives a polynomial alignment length at
which the lower bound is exponential in $n^2\log n$. The proof uses a large $K$ and gives no practical threshold.

\smallskip
\noindent\emph{One proposed tree.}
The heat bath computes the weight of every possible reattachment.
Does rapid mixing require this much work per step? The same
separation holds for a Metropolis chain that evaluates at most
one new tree per proposal.

\begin{extension}\label{ext:metropolis}
Under the hypotheses of the main theorem or of
Theorem~\ref{ext:joint}, choose the same cut as the SPR heat
bath, propose a uniformly random reattachment, and accept the
move with probability equal to the proposed weight divided by
the current weight, capped at one. On the same data event
this chain has the specified stationary distribution and
mixes in $O(n^4)$ transitions, for either target.
\end{extension}

\subsection{Prior work}
Mossel and Vigoda \cite[Theorem~7]{mv} proved slow mixing
for mixtures of two tree topologies, including examples for
the JC model. Their obstruction survives SPR and even tree
bisection and reconnection. Štefankovič and Vigoda
\cite[\S9, Theorem~32]{heterogeneous} proved slow mixing for NNI
with heterogeneity in branch lengths on a common generating
topology. Their paper leaves open how much larger moves help in
that example.

For a single generating tree with sufficiently short branches,
Štefankovič and Vigoda \cite[Theorem~1.1 and \S3]{sv} proved
rapid mixing for the SPR heat bath. They related likelihood
to a weighted sum of cuts and found improving moves by bringing
subtrees together. A related argument gives SPR improvement for
binary characters compatible with a unique binary tree
\cite[Theorem~2]{urheim}. Here some of the splits in the data
are incompatible. Their relative frequencies
certify the strict improvements that we use.

Empirical studies have found separated regions of high posterior
density \cite{whidden}. In particular, Gao et al.\ \cite[pp.~4--5 and Fig.~4]{gao}
observed peaks one SPR move apart with lower densities along
a connecting NNI path. A direct move between two peaks helps
only if the chain makes it often enough. Moreover, rapid mixing
requires control from every starting tree.

\subsection{Proof strategy}
We choose split frequencies on five taxa so that one tree beats
every interchange neighbor and loses to a tree one leaf move
away. We enlarge the example by replacing a leaf by a subtree
common to both generating trees. From any tree that breaks
this subtree an SPR move can restore one missing split.

On short branches, a site showing a split usually comes
from one change. A candidate tree needing an extra change
pays about $\log(1/s)$ in log likelihood for that site.
The main estimate compares the likelihood on each pair
of trees related by these moves. It keeps most fitted branch lengths
and accounts
for the probability of all sites whose observed letters agree
on the clade being restored. This avoids a separate approximation
for every topology. The data need only satisfy simultaneous
bounds on the counts of the generating splits and on the
remaining nonconstant columns.

Finally, stationarity bounds the probability of leaving the
interchange trap. For the heat bath we estimate the expected
increase in log weight and sum the estimate over time. Section~2
proves the main theorem. Section~3 bounds the cost of integrating
branch lengths uniformly as $n$ grows. Section~4 treats the
Metropolis proposal.

\section{Proof of the main theorem}\label{sec:proof}

\subsection{A tree that beats all its interchange neighbors}
An edge divides the leaves into two sets, giving a \emph{split}.
A tree displays a split if one of its edges gives that split.
Call a pair of leaves incident to the same internal vertex a
\emph{cherry}. On five leaves the two cherries determine the tree.
Write $04,12$ for the tree with cherries $\{0,4\}$ and
$\{1,2\}$. Use the trees
\[
 T_0=04,12,\qquad T_1=03,14.
\]
For a split $R$, the \emph{cut} $k_T(R)$ is the minimum number
of changes on edges of $T$ needed to produce one fixed letter
on one side of $R$ and a different fixed letter on the other.
On five leaves a pair split has cut one if displayed, two
otherwise. Changing both pendant edges of the pair always works.

Give the pair splits the integer weights
\[
 \begin{array}{c|rrrr}
 R &12&04&14&03\\ \hline
 b_R&1&2&3&1
 \end{array}
\]
and set $C(T)=\sum_R b_R k_T(R)$. Equivalently, $C(T)$ is
$14$ minus the sum of the weights on the cherries of $T$, with
unlisted cherries worth zero.

\begin{lemma}\label{lem:core}
The unique minimum is $C(T_1)=10$. The tree $T_0$ has score $11$
and all its NNI neighbors have score at least $12$. A leaf SPR
takes $T_0$ to $T_1$. Every tree different from $T_1$ has a
strictly improving leaf SPR.
\end{lemma}
\begin{proof}
The only way to collect weight four with disjoint cherries is
to take $03,14$. An interchange keeps one cherry and replaces
the other. The neighbors of $T_0$ are $03,12$, $04,13$,
$04,23$ and $12,34$, with scores $12,12,12,13$.
Pruning leaf $4$ of $T_0$ and attaching it to the pendant
edge at $1$ gives $T_1$.

Two trees are one leaf move apart if deleting the leaf gives the
same quartet. A cherry avoiding the removed leaf specifies one
side of the quartet split. This test gives the following moves
directly to $T_1$.
\[
\begin{array}{c|rrrrrr}
 T &02,14&04,12&14,23&03,12&04,23&03,24\\
 \text{leaf}&0&4&0&1&0&1\\[3pt]
 T &12,34&01,23&01,24&02,13&02,34&13,24\\
 \text{leaf}&4&0&1&3&3&1
\end{array}
\]
From $04,13$ move leaf $4$ to obtain $02,14$.
From $01,34$ move leaf $1$ to obtain the same tree.
These moves decrease scores $12$ and $14$ to $11$.
This exhausts the pairs of disjoint cherries.
\end{proof}

\subsection{The generating trees and the data}
Replace leaf $2$ of both trees by the same rooted binary tree $G$
on leaves $2,5,6,\ldots,n-1$. Start at leaf $2$ and attach the
new leaves in order, making the new leaf and the current tree
children of a new root at each step. Each nonsingleton clade
of this comb has a leaf as one child. The edge that entered leaf
$2$ enters $G$. For $n=5$ there is just the original leaf.
Call the resulting pair $U_0,U_1$.

A core split puts all of $G$ on the side formerly containing
leaf $2$. Use the four core pair splits above and give each
of their edges length $s b_R$ on the tree that displays it.
All other edges, including pendant edges, are shared and
have length $s$. The \emph{extra splits} correspond to the
nonsingleton clades of $G$, including $G$ itself if it has
more than one leaf. The set $\mathcal R$ of all splits of
the generating trees includes all pendant splits and has
size $2n-1$. Put
\[
 w_R=\begin{cases}
  b_R/2 &\text{for the core pair splits},\\
  1 &\text{for shared splits}.
 \end{cases}
\]
Thus $s w_R$ is the mean length of the edge for $R$ over
the generating pair, counting a missing edge as zero.

\subsection{Relative site probabilities}
In the Jukes--Cantor (JC) model the ancestral letter is uniform
on four letters. Along a branch of length $t$ a letter changes
with probability
\[
 J(t)=\tfrac34(1-e^{-4t/3}).
\]
A change leads to each of the other letters with equal probability.
Different branches evolve independently given their starting letters.
The model gives the same distribution at the leaves for any choice
of root.

Identify the letters with the elements of $(\mathbb Z/2)^2$.
Root the candidate tree $T$ at leaf $0$ and subtract its letter
from each other leaf letter. Call the resulting vector $x$ a
relative pattern, and write $o$ for the all-zero vector. With
$m=2n-3$ edges, let $v_e$ be the indicator vector for the
side of edge $e$ away from the root. Edge $e$ adds an independent
increment $z_e$, zero with probability $1-a_e$ and each other
letter with probability $a_e/3$, where $a_e=J(t_e)$. Thus
\[
 x=\sum_e v_e z_e,\qquad
 f_T(x;a)=\Prob_a\Big\{\sum_e v_e z_e=x\Big\}.
\]
The root letter is uniform independently of the increments. Hence
the full pattern probability is $f_T(x;a)/4$. We drop the common
factor $4^{-N}$ from the likelihood and use
\[
 F_T(a)=\prod_{j=1}^N f_T(x_j;a),\qquad
 M_T=\max_{a\in[0,3/4]^m} F_T(a).
\]
These polynomials are continuous. The maximum on the closed cube
equals the supremum over finite positive lengths.

When reading states and splits from a relative pattern we
adjoin the anchor coordinate $x_0=0$. In particular the vector
with all other entries equal to the same nonzero letter
represents the pendant split at $0$. For any split $R$, let
$A_R$ consist of the patterns with two letters specifying $R$.
Write $A_*$ for the nonconstant patterns outside the classes
$A_R$ with $R\in\mathcal R$.
The columns $v_e$ are distinct and nonzero. With one change, on
edge $e$, the pattern lies in the class of that edge's split.
Each such pattern has a unique one-change realization. With
$A=\sum_e a_e$, the probability of any change is at most $A$
and the probability of at least two is at most $A^2$, by
summing over edges and over pairs of edges.

\begin{lemma}\label{lem:site}
For every $x$ and every edge $i$, $f_T(x;a)\le 1-a_i$. Also
\begin{align*}
  1-A &\le f_T(o;a)\le 1-A+2A^2,\\
  (a_i/3)(1-A)&\le f_T(x;a)\le a_i/3+A^2
    \qquad\text{if $i$ displays the split of $x$}.
\end{align*}
An assignment realizing $x$ by $k$ changes on edges with
$a_e\ge b\ge0$ gives $f_T(x;a)\ge (b/3)^k(1-A)$.
If every increment probability at a second fit is at least $r$
times the corresponding probability at the first, $r\ge0$,
then every pattern probability at the second is at least
$r^m$ times its value at the first.
\end{lemma}
\begin{proof}
Fix the increments off $i$. At most one value at $i$ gives $x$,
since $v_i$ has a nonzero entry. The largest atom of its law
is $1-a_i$. To bound the constant pattern, use
\[
  1-A\le\prod_e(1-a_e)\le1-A+A^2 .
\]
The lower bound follows from the union bound and the upper bound
from the first two terms of inclusion-exclusion for the union.
One change cannot produce $o$, so the remaining mass is at most
$A^2$. The same remainder bound applies to a pattern with a unique
one-change realization. An individual assignment gives the stated
lower bound by requiring no changes on all remaining edges.
The last assertion follows by multiplying over edges and summing
over assignments.
\end{proof}

\subsection{The scale and the frequency event}
The following choices will let us use the same proof at fixed
and growing $n$. Write $L=\log(1/s)$, $u=L/10^4$ and put
\[
 \delta=se^{-u},\qquad T_* = se^{u/2},\qquad H=se^u.
\]
Here $\delta$ is a floor for fitted coordinates, $T_*$ bounds
the coordinates at any maximizer, and $H$ bounds their sum
even after a local move.

\begin{lemma}\label{lem:scale}
If $L\ge10^6$ and $n\le e^{u/10}$, then
\begin{align}
  n\delta&\le s,\qquad 16n^2sL\le T_*,
  \qquad 4n T_*\le H\le1/4,\label{eq:coords}\\
  10^5 n H^2&\le s,\qquad 2n(H+3H^2/\delta)\le1,
  \qquad e^{-2L}\le\delta/3.\label{eq:err}
\end{align}
\end{lemma}
\begin{proof}
Since $L\le10^5 e^{u/10}$ and $u\ge100$, we have
$16n^2L\le16\cdot10^5 e^{3u/10}\le e^{u/2}$.
This and $4n\le e^{u/2}$ give \eqref{eq:coords}. For
\eqref{eq:err}, $10^5 n H^2/s\le e^{20+21u/10-L}\le1$ and
$2n(H+3H^2/\delta)\le8e^{-L+31u/10}\le1$. The last
bound follows from $L\ge u+\log3$.
\end{proof}

Assume the hypotheses of Lemma~\ref{lem:scale} for the rest of
the proof. For a class $A$ write $C_A$ for its observed count.
Let $\mathcal E$ be the event
\begin{equation}\label{eq:counts}
  |C_{A_R}-Nsw_R|\le Ns/10^4\quad(R\in\mathcal R),\qquad
  C_{A_*}\le Ns/(10^4n).
\end{equation}
On $\mathcal E$ there are at most $4nNs$ nonconstant columns,
since each split contributes at most $1.6Ns$.

\begin{lemma}\label{lem:counts}
If $Ns\ge10^{11} n^2$, then
$\Prob(\mathcal E^c)\le\exp(-Ns/(2\cdot10^{10}n))$.
\end{lemma}
\begin{proof}
On either generating tree, the sum of all change probabilities
is at most $6ns\le H$. For each $R$, the event $A_R$ agrees
with a change on the corresponding edge whenever fewer than
two changes occur. For a missing edge take the empty event.
The two event probabilities therefore differ by at most $H^2$.
For $0\le t\le3/4$, $J(t)\le t$ and $|J(t)-t|\le2t^2$
by the exponential series. Averaging over the generating pair
gives, for the one-site law $p$,
\[
 |p(A_R)-sw_R|\le3H^2\le s/20000,\qquad
 p(A_*)\le H^2\le s/(20000n).
\]

If $p(A)=a$ and $|t|\le1$, independence gives
\[
 \E e^{tC_A}=(1+a(e^t-1))^N\le \exp(Na(t+t^2)),
\]
using $|e^t-1-t|\le t^2$.
Apply Markov's inequality with $t=10^{-5}$ for the upper
deviation of $C_{A_R}$ and $t=-10^{-5}$ for the lower.
Since $p(A_R)\le2s$, each tail has probability at most
\[
 \exp\big(N(-|t|s/20000+2st^2)\big)\le e^{-Ns/10^{10}} .
\]
Taking $t=1/2$ for $C_{A_*}$ gives the bound
$\exp(-Ns/(80000n))$. Summing these probabilities gives
at most $(4n+1)\exp(-Ns/(10^{10}n))$. The size assumption
allows us to absorb $4n+1\le e^{4n}$ in half the exponent.
\end{proof}

\subsection{Localizing the maximum}
All remaining comparisons in this section are deterministic on
$\mathcal E$. Write $g=NsL/8$ and assume $Ns\ge10^{11}n^2$.

\begin{lemma}\label{lem:fit}
On every tree $M_T\ge e^{-128n^2g}$. Every maximizing coordinate
is at most $T_*$. There is a fit $a\in[\delta,T_*]^m$ with
$F_T(a)\ge e^{-4Ns} M_T$.
\end{lemma}
\begin{proof}
We use $1-h\ge e^{-2h}$ for $0\le h\le1/2$, which follows
by multiplying $e^{2h}\ge1+2h$ by $1-h$. At any fit with
coordinates at least $\delta$ and total at most $H$, a pattern
can be realized by changing just the pendant edges of leaves
whose letters differ from the anchor. Thus
\begin{equation}\label{eq:universal}
 f_T(x;a)\ge(\delta/3)^n(1-H)\ge e^{-3nL}.
\end{equation}
Set every coordinate to $s$. The total is at most $2ns\le H$,
and the constant pattern has probability at least
$1-2ns\ge e^{-4ns}$. Multiplying over the data gives
\[
 M_T\ge\exp(-4nNs-3nL\cdot4nNs)\ge \exp(-16n^2NsL).
\]
At a maximizer, Lemma~\ref{lem:site} gives
$M_T\le(1-a_i)^N\le e^{-Na_i}$ for each $i$, so
$a_i\le16n^2sL\le T_*$. Replace each $a_i$ by
$\max\{a_i,\delta\}$. Only the zero-increment probabilities
can decrease. Each remains at least $1-\delta$ times its former
value, so the likelihood ratio is at least
$(1-\delta)^{mN}\ge e^{-2mN\delta}\ge e^{-4Ns}$.
\end{proof}

\subsection{A comparison for local moves}
Consider a move from a tree $T$ to a tree $V$. Start with the
fit $a$ of Lemma~\ref{lem:fit}. We will specify a fit $b$ on
$V$, with all coordinates at least $\delta$, satisfying
\begin{equation}\label{eq:sum}
 A=\sum_e a_e\le H,\quad B=\sum_e b_e\le H,\quad B\le A+8s.
\end{equation}
Write $f(x)=f_T(x;a)$ and $h(x)=f_V(x;b)$. The following estimates
explain which costs can be incurred on many split classes and
which must be confined to a few.

\begin{lemma}\label{lem:ratios}
Under \eqref{eq:sum} the log ratio $\log(h(x)/f(x))$ admits the
following lower bounds.
\begin{enumerate}
\item For the constant pattern the bound is $-18s$.
\item For any split pattern whose displaying edge is retained
with equal or larger coordinate the bound is $-1/n$.
\item Suppose $k,l\in\{1,2\}$, any realization on $T$ takes at
least $k$ changes, and a realization on $V$ uses $l$ changes
on edges of coordinate at least $s$. The bound is
$(k-l-1/1000)L$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:site},
$f(o)-h(o)\le B-A+2H^2\le9s$ and $h(o)\ge1-H\ge1/2$.
Hence $f(o)/h(o)\le1+18s$. For an edge with old coordinate
$p\ge\delta$, the same lemma gives
\[
 \frac{f(x)}{h(x)}\le\frac{p/3+H^2}{(p/3)(1-H)}
 \le1+2(H+3H^2/\delta)\le1+1/n .
\]
For the last assertion, $f(x)\le H^k$ by the change count
bounds, and $h(x)\ge(s/3)^l(1-H)$. Thus
\[
 \log\frac{h(x)}{f(x)}
 \ge(k-l)L-ku-l\log 3-1
 \ge (k-l-1/1000)L.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:gain}
Suppose \eqref{eq:sum} holds and there is a set
$I\subseteq\mathcal R$ with $|I|\le10$ such that
Lemma~\ref{lem:ratios}(3) applies to each $R\in I$ with
$k_R,l_R$ satisfying
\begin{equation}\label{eq:score}
  \sum_{R\in I}w_R(k_R-l_R)\ge 1/2.
\end{equation}
If the log ratio is at least $-1/n$ for every pattern of a
split outside $I$ in $\mathcal R$, then $M_V\ge e^{2g} M_T$.
\end{lemma}
\begin{proof}
Set $d_R=k_R-l_R$. By \eqref{eq:counts}, $|d_R|\le1$
and $C_{A_R}\le1.6Ns$,
\[
 (d_R-1/1000)C_{A_R}\ge Ns(d_Rw_R-1/500).
\]
Hence the classes in $I$ contribute at least $0.48NsL$ to the
log likelihood ratio. Other split classes cost at most $4Ns$
in total, and constant sites cost at most $18Ns$. Each exceptional
site costs at most $3nL$ by \eqref{eq:universal}, so these cost
at most $3NsL/10^4$. Subtracting $4Ns$ for the floor in
Lemma~\ref{lem:fit} leaves at least $NsL/4=2g$.
\end{proof}

\subsection{Installing a missing clade}
We first treat the move for which some of the generating
splits can have large cut values on both trees.

\begin{lemma}\label{lem:repair}
If $T$ lacks an extra split, an SPR move to some $V$ gives
$M_V\ge e^{2g}M_T$.
\end{lemma}
\begin{proof}
Take a smallest missing clade $D$ of the comb. Its children
are a single leaf $\ell$ and a displayed clade $P$, possibly
another leaf. Prune $P$ and suppress its exposed attachment,
then reattach $P$ beside $\ell$. Its old attachment could not
have been the parent of $\ell$, since $D$ was missing. So the
edge at $\ell$ is available for this regraft.

When suppressing the attachment, merge its two remaining edges
of coordinates $p,r$ into one with coordinate
\begin{equation}\label{eq:merge}
 d=p+r-4pr/3 .
\end{equation}
The sum of the two old increments is a JC increment with this
coordinate. Its mass at zero is $(1-p)(1-r)+pr/3$ and the
three other masses are equal. In particular
$\max(p,r)\le d\le p+r$ and $d\le3/4$.
Use the former pendant edge at $\ell$ as the stem of $D$, raising
its coordinate to $s$ if smaller. Give the two new child
edges coordinate $s$. Keep all other coordinates, including
those internal to $P$. The sum increases by at most $3s$,
and all coordinates lie between $\delta$ and $2T_*$, which
gives \eqref{eq:sum}.

\smallskip
\noindent\emph{Patterns constant on $D$.}
For any such pattern $x$ the probability of its restriction
to the leaves outside $P$ on the suppressed tree is at least
$f(x)$. Indeed, dropping the observations in $P$ takes a
marginal and \eqref{eq:merge} preserves that marginal. Every
assignment on this remaining tree giving the restriction
realizes $x$ on $V$ if there are no changes on the child edges
or inside $P$. The letter at $\ell$ then extends to all of $D$.
The anchor is outside $G$. The possible increase on the stem
retains at least a fraction $1-s$ of each increment probability,
and the added no-change conditions have probability at least
$1-H$. Thus
\begin{equation}\label{eq:projection}
 h(x)\ge (1-s)^m(1-H)f(x)\ge (1-2H)f(x)\ge e^{-1/n}f(x).
\end{equation}
Here $(1-s)^m\ge 1-ms\ge 1-H$. For the last inequality, \eqref{eq:err} and $H\ge\delta$
give $4nH\le1$. This comparison applies even if many changes
are needed to realize $x$ on the remaining tree.

\smallskip
\noindent\emph{Splits for the score comparison.}
Use $I$ consisting of $D$ and its two children, meaning the
splits at their entering edges. For $D$ take $k_D=2$ and
$l_D=1$. The split was missing, and its new edge has coordinate
at least $s$. For each child take $k=l=1$. Hence the sum
in \eqref{eq:score} is $w_D=1$. A generating split within $P$
retains its displaying edge by minimality of $D$. Every other
generating split outside $I$ gives patterns constant on $D$,
since the clades of $G$ are nested or disjoint and all core
pair splits keep $G$ together. Lemma~\ref{lem:ratios}(2) and
\eqref{eq:projection} give the remaining comparisons in
Lemma~\ref{lem:gain}.
\end{proof}

\subsection{Moves involving the core}
Call a tree displaying all extra splits a lifted core. Indeed,
these splits specify all of $G$, so contracting it to leaf $2$
recovers a five-leaf tree. On a lifted core, a core pair split
has exactly the cut of its five-leaf version. A realization on
the core extends to $G$ with no changes inside it. Conversely
one can restrict to one representative of $G$ and suppress
degree-two vertices, which cannot increase the number of changes.

\begin{proposition}\label{prop:moves}
Each of the following comparisons $T\to V$ has
$M_V\ge e^{2g}M_T$.
\begin{enumerate}
\item $U_0\to U_1$.
\item $T\to U_0$ for every NNI neighbor $T$ of $U_0$.
\item For every $T\ne U_1$, at least one SPR move $T\to V$.
\end{enumerate}
\end{proposition}
\begin{proof}
Between lifted cores, suppose the integer core score falls.
Set all seven core coordinates of the new tree to $s$,
including the edge entering $G$. Keep every coordinate
strictly inside $G$. These choices satisfy \eqref{eq:sum}.
Use $I$ consisting of the four pair splits and the five
pendant splits of the contracted core. For the pairs take
the actual cuts and realize them on the core. For the other
splits in $I$ take $k=l=1$. The sum in \eqref{eq:score}
is half the drop in integer score. All remaining generating
splits retain their edges, so Lemma~\ref{lem:gain} applies.

This proves the first comparison and the third for lifted cores
by Lemma~\ref{lem:core}. A move of leaf $2$ moves all of $G$
in the lift. Lemma~\ref{lem:repair} gives the third comparison
for all other trees.

An NNI on either internal edge of the contracted core of $U_0$ preserves $G$ and changes the
core to an NNI neighbor, so the preceding argument applies
toward $U_0$. An NNI on an extra edge destroys just its split
$R$. On restricting to a representative of $G$, one of the
branches around that edge disappears, so the restricted tree is
still $T_0$. Thus every old core pair cut is at least its value
on $T_0$. Reset the seven core coordinates of $U_0$ to $s$,
set the restored edge to $s$ if it is outside the core, and
retain all remaining common coordinates. This raises the sum
by at most $8s$. Take the preceding set $I$ together with $R$.
For $R$ take $k=2,l=1$, including when $R$ is the stem split
of $G$. For each pair take $k=l$ equal to its cut on $T_0$,
and for every other split in $I$ take $k=l=1$. This gives
\eqref{eq:score} with left side one, proving the second
comparison.
\end{proof}

\subsection{Integrating over branch lengths}
Write $W_T$ for the integral of $F_T$ under the specified prior
in change coordinates. For $0<r<1$ and a legal fit $a$ define
\[
 Q(a,r)=\prod_e[ra_e,ra_e+(1-r)3/4].
\]

\begin{lemma}\label{lem:integrate}
If every box $Q(a,r)$ has prior mass at least $v_T(r)$, then
\begin{equation}\label{eq:box}
 v_T(r) r^{mN} M_T \le W_T \le M_T.
\end{equation}
At fixed $n,s$, for all sufficiently large $N$,
\begin{equation}\label{eq:coverage}
  e^{-g}M_T\le W_T\le M_T
\end{equation}
simultaneously for all trees and all data.
\end{lemma}
\begin{proof}
Every fit in $Q(a,r)$ gives each increment at least $r$ times
its probability at $a$. Integrating over the box at a maximizer
and using Lemma~\ref{lem:site} gives \eqref{eq:box}. The map
$J$ carries positive finite lengths onto $(0,3/4)$, so each
box has a middle third in every coordinate whose product has
positive mass. It stays inside $Q(a',r)$ for $a'$ in a neighborhood
of $a$. A finite cover of the cube gives a uniform positive
$v_T(r)$ for each fixed $r<1$.

Take $r=\exp(-sL/(32n))$. Then $r^{mN}\ge e^{-g/2}$, and
$v_T(r)\ge e^{-g/2}$ for all sufficiently large $N$.
There are finitely many topologies, so we may use the largest
of their thresholds.
\end{proof}

Let $w(T)$ denote either choice of weight, $W_T$ or $M_T$.
We use likelihood as a weight, equivalently the exponential
of the optimized log likelihood in the profile case, as in
\cite[(2.19) and \S3]{sv}. By \eqref{eq:coverage} and
Proposition~\ref{prop:moves},
\begin{equation}\label{eq:improve}
 \log w(V)-\log w(T)\ge g
\end{equation}
for all the comparisons in that proposition. By
Lemma~\ref{lem:fit}, $e^{-256n^2g}\le w(T)\le1$.
We use this last bound for the range of the log weights.

\subsection{Mixing on the same target}
Let $\pi$ be the normalized weight and
$\TV(p,q)=\frac12\sum_x |p(x)-q(x)|$.
For a transition matrix $P$ write $P^t(x,\cdot)$ for the law
at time $t$ from $x$.

\begin{lemma}\label{lem:slow}
For any NNI chain $P$ stationary for $\pi$ and any integer
$t\le e^{g/2}$,
\[
 \TV(P^t(U_0,\cdot),\pi)\ge1/2 .
\]
\end{lemma}
\begin{proof}
The comparison with $U_1$ gives $\pi(U_0)\le e^{-g}$.
For each NNI neighbor $y$ of $U_0$, stationarity and
\eqref{eq:improve} give
\[
 \pi(U_0)P(U_0,y)\le \pi(y)\le e^{-g}\pi(U_0).
\]
There are $2(n-3)$ neighbors, two per internal edge. By a union
bound on the first departure time, the distance at time $t$
is at least
\[
  P^t(U_0,U_0)-\pi(U_0)\ge 1-(2nt+1)e^{-g}.
\]
This is at least $1/2$ since $g\ge256n^2$ and
$e^{g/2}\ge1+g/2$.
\end{proof}

In the SPR heat bath of \cite[\S1.2]{sv}, choose an edge uniformly.
At a pendant edge detach the leaf. At an internal edge choose either
side with equal probability. Suppress the exposed degree-two
vertex of the remaining tree. Choose an edge of this tree for
reattachment with probability proportional to the weight of the
resulting topology, including the original position.

A cut for the heat bath specifies a detached subtree and a remaining
tree. All reattachments for this cut form a block $B$. The cut
has the same probability from each member of $B$. The partition
of leaves on the two sides determines an edge, and the detached
side determines the orientation. In particular, restoring the cut
from another member detaches the same rooted subtree. The distinct
attachment edges give distinct labelled trees, and the block includes
the starting tree. Add probabilities of cuts with identical blocks
and denote the result by $k(B)$. For each state $x$,
\[
  \sum_{B\ni x} k(B)=1,\qquad
  k(B)>0\quad\Longrightarrow\quad
     k(B)\ge1/(4n),\quad |B|\le 2n.
\]
Indeed any one cut has probability at least $1/(2m)$ and there
are fewer than $2n$ attachment edges.

For example, on five taxa each leaf deletion gives a block
of five trees with probability $1/7$. Detaching a cherry gives
a block of three trees with probability $1/14$. Choosing the
opposite orientation of either internal edge leaves just one
possible attachment. These orientations together contribute
$1/7$ to the singleton block.

\begin{lemma}\label{lem:drift}
The SPR heat bath $P$ is stationary for $\pi$. For
$V(x)=\log w(U_1)-\log w(x)$,
\begin{equation}\label{eq:drift}
 \sum_y P(x,y)V(y)\le V(x)+2n-\frac{g}{4n}\ind_{x\ne U_1}.
\end{equation}
\end{lemma}
\begin{proof}
Within $B$ draw $y$ with probability $p_B(y)=w(y)/\sum_{v\in B}w(v)$.
For $x,y\in B$ the flow $\pi(x)k(B)p_B(y)$ is symmetric in
$x,y$, giving detailed balance after summation.
For any $v\in B$, the inequality $\log t\le t-1$ gives
\[
 \sum_{y\in B}p_B(y)\log\frac{w(v)}{w(y)}
 \le \sum_{y\in B}p_B(y)\left(\frac{w(v)}{w(y)}-1\right)
 = |B|p_B(v)-1\le2n.
\]
Thus the mean log weight in the block is at least $\log w(v)-2n$.
Use $v=x$ except on one block containing an improving move if
$x\ne U_1$. Such a block exists by Proposition~\ref{prop:moves}.
Use that move's destination for $v$ there and apply
\eqref{eq:improve}. Averaging over the cuts gives \eqref{eq:drift}.
\end{proof}

\begin{lemma}\label{lem:fast}
For every initial tree $x$ the heat bath satisfies
$\TV(P^t(x,\cdot),\pi)\le1/8$ at $t=64\cdot256n^3$.
\end{lemma}
\begin{proof}
Write $a=2n$, $h=g/(4n)$ and $z=U_1$.
The strict improvement from every state other than $z$ implies
that $z$ uniquely maximizes $w$. Thus $0\le V\le256n^2 g$.
Averaging \eqref{eq:drift} against a law $p$ gives
\[
 h(1-p(z))+\E_{pP}V\le\E_p V+a.
\]
In particular $h(1-\pi(z))\le a$. The distance from a law $p$
to the point mass at $z$ is $1-p(z)$. The triangle inequality
therefore gives
\begin{equation}\label{eq:average}
 h\TV(p,\pi)+\E_{pP}V\le\E_pV+2a.
\end{equation}
Total variation contracts under a Markov transition by the
triangle inequality and unit row sums. Hence the distance to
$\pi$ at time $t$ is no greater than the average over the first
$t$ times, starting at time zero. Summing \eqref{eq:average}
over these times gives
\[
 \TV(P^t(x,\cdot),\pi)
 \le\frac{256n^2g}{th}+\frac{2a}{h}
 =\frac{4\cdot256n^3}{t}+\frac{16n^2}{g}\le\frac18.\qedhere
\]
\end{proof}

\begin{proof}[Proof of the main theorem]
For fixed $n$ choose $s$ as in Lemma~\ref{lem:scale} and then
$N$ large enough for Lemmas~\ref{lem:counts} and
\ref{lem:integrate}. On $\mathcal E$, Lemmas~\ref{lem:slow}
and \ref{lem:fast} put the distances on opposite sides of
$1/(2e)$ for the stated times. For instance, we may take
$c=s/(2\cdot10^{10}n)$ and $c'=sL/16$.
\end{proof}

\section{A polynomial sample size}\label{sec:growing}

\begin{proof}[Proof of Theorem~\ref{ext:joint}]
If $t$ has the exponential distribution of rate $4/3$,
then $J(t)$ is uniform on $[0,3/4]$. Independence gives
$Q(a,r)$ mass $(1-r)^m$ at every center $a$. Take
$r=e^{-1/N}$. Since $e^{1/N}\ge1+1/N$, we have
$1-r\ge1/(N+1)$. Thus \eqref{eq:box} gives
\[
 W_T\ge\exp\big(-m(1+\log(N+1))\big)M_T.
\]
For arbitrarily large $N$ we need to absorb the logarithm at
the given sample threshold. Since $s=e^{-L}\le1$,
\[
 \log(N+1)\le L+\log(Ns+1)
 \le L+n+(Ns+1)/n,
\]
where the second inequality follows by writing $Ns+1$ as
$n\cdot((Ns+1)/n)$ and bounding each logarithm by its argument.
For $Ns\ge10^{11}n^2$ we have $2n+2n^2+2\le Ns$ and
$2nL\le NsL/16$. Hence
\begin{equation}\label{eq:budget}
 m(1+\log(N+1))\le 2nL+3Ns\le NsL/8=g .
\end{equation}
This proves \eqref{eq:coverage} throughout the stated range.

Take $K=10^6$ and $C=10^{11}$. Since $\log n\ge1$, the
assumption $s\le n^{-K}$ ensures the hypotheses of
Lemma~\ref{lem:scale}. The frequency estimate in
Lemma~\ref{lem:counts} and the mixing bounds of
Lemmas~\ref{lem:slow} and \ref{lem:fast} therefore apply
with $c=1/(2\cdot10^{10})$.
\end{proof}

\section{One proposed regraft per step}\label{sec:metropolis}
\begin{proof}[Proof of Theorem~\ref{ext:metropolis}]
Choose the cut as in the heat bath and propose a uniformly random
attachment on the remaining tree, including the original position.
The proposal kernel is
\[
 Q(x,y)=\sum_{B\ni x,y} k(B)/|B|.
\]
This is the heat bath at unit weights, hence stochastic, and is
symmetric. With acceptance probability
$\alpha(x,y)=\min\{1,w(y)/w(x)\}$ and rejection resulting in
a self-loop, off-diagonal flows are symmetric because
$w(x)\alpha(x,y)=\min\{w(x),w(y)\}$.
Thus the target is stationary. The proposal uses no information
about the generating pair.

As in Lemma~\ref{lem:drift} use
$V(x)=\log w(U_1)-\log w(x)$. For a proposed $y$, the conditional
mean increase in $V$ is
\[
  \alpha(x,y)\log\frac{w(x)}{w(y)}\le 1.
\]
Indeed the expression is nonpositive for an upward move in weight.
For a downward move, put $r=w(y)/w(x)$ and use
$r\log(1/r)\le1-r$. At $x\ne U_1$ there is an improving
attachment $y$ as in \eqref{eq:improve}. Its block has probability
at least $1/(4n)$ and size at most $2n$, so $Q(x,y)\ge1/(8n^2)$.
This proposal is accepted and decreases $V$ by at least $g$.
Consequently the Metropolis kernel $P$ obeys
\begin{equation}\label{eq:metrodrift}
 \sum_y P(x,y)V(y)\le V(x)+1-
   \frac{g}{8n^2}\ind_{x\ne U_1}.
\end{equation}
Repeat the averaging argument in Lemma~\ref{lem:fast} with
$a=1$ and $h=g/(8n^2)$. From any start,
\[
 \TV(P^t(x,\cdot),\pi)\le
 \frac{8\cdot256n^4}{t}+\frac{16n^2}{g}\le1/8
 \quad\text{at }t=128\cdot256n^4,
\]
since $g\ge256n^2$. The data event and the NNI lower bound are
unchanged.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}
The slow chain can spend exponentially long at a tree that carries
an exponentially small fraction of the target mass. Every NNI neighbor
has still less mass. A cut chosen with probability
of order $1/n$ gives the heat bath access to a much more probable
tree. The drift estimate compares the guaranteed gain in log weight
from such a move with the cost of choosing among the attachments.
The range of the log weights then bounds the time the chain can
spend away from the mode.

\subsection{Open questions and promising directions}
For data from one short-edge JC tree, must an NNI chain with
a natural choice of proposal mix rapidly? All the generating
splits are then compatible. A tree with no strictly improving
interchange may still admit a sequence of ties in the weighted cut
score leading to an improvement. One approach is to study which minimum-change
assignments survive those ties and then compare the next terms
of the likelihood.

For the uniform Metropolis proposal, can one bound the mixing
time by $O(n^3)$? The proof charges for finding a particular
improving cut and then for finding one attachment within it.
Counting the other improving moves at trees missing many clades
might give a better drift estimate. A related question concerns
initialization. It would be useful to determine how often common
starting procedures place an NNI chain in the region of $U_0$.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI tools developed the
mathematical arguments, prepared the paper and software, and
formalized the proofs. Separate AI reviews examined priority,
the proof, the formal statements and the exposition. No human
verification of the mathematics is claimed.

\subsection{Lean formalization}
The formalization \cite{lean} proves the separation on five
taxa from the explicit cherries, split columns, generating lengths,
block probabilities and NNI neighborhood. It defines JC sites by
independent increments and works with the relative patterns. Its
conclusions bound total variation for every starting state of either SPR chain and from the specified trap for any chain stationary
for the target and obeying the NNI support restriction there.

For general $n$, Lean proves the sampling, likelihood, integration
and mixing estimates given the block law, the boundary of the
trap and witnesses for the core comparisons and repairs. The
paper supplies those geometric data for the comb in
Proposition~\ref{prop:moves} and the block calculation preceding
Lemma~\ref{lem:drift}. The edge indices
in the formal projection can be chosen consistently by fixing one
repair per incomplete tree and numbering backwards from the lifted
cores. The smallest missing clade grows at each repair. Keep the
indices on the retained edges, give one suppressed edge the merged
edge's index and the other the index of the new child edge at the
singleton. This determines an indexing without conflict.

The uniform anchor argument, the interpretation of the closed
cube maximum as a supremum over positive finite lengths, and the
change of variables for the exponential prior are given here.
Lean uses the cube coordinates directly.

\end{document}